\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Pol}{\mathcal P}
\newcommand{\bu}{\mathbf u}
\title{Computability of the Dirichlet P\'olya constant}
\date{\today}
\begin{document}

\begin{abstract}
In every fixed dimension, the optimal constant in the Dirichlet P\'olya
inequality is computable. Given any positive rational tolerance, a
finite calculation in rational arithmetic encloses the constant in an
interval of smaller width. It also exhibits a polyhedral open set and a
rank whose eigenvalue-volume ratio lies in that interval. The proof
transfers low modes from arbitrary bounded open sets to a finite list of
trial spaces. This post serves as an accompanying document to an upcoming article by its contributor.
\end{abstract}
\maketitle

How much volume does it take to support $k$ Dirichlet modes of energy
at most one? Write $\lambda_k(\Omega)$ for the $k$th Dirichlet eigenvalue
of a nonempty bounded open set $\Omega\subset\R^n$, counted with
multiplicity and defined by the Dirichlet form on $H^1_0(\Omega)$. The
least volume per mode is
\begin{equation}\label{eq:energy-one}
 \Pol_n=\inf_{\lambda_k(\Omega)\leq1}\frac{|\Omega|}{k}
       =\inf_{\Omega,\,k\geq1}\frac{|\Omega|\lambda_k(\Omega)^{n/2}}{k},
\end{equation}
where the two infima agree because a dilation makes $\lambda_k(\Omega)=1$.
Weyl's law on a cube gives $\Pol_n\leq W_n=(2\pi)^n/\omega_n$, where
$\omega_n$ is the volume of the unit ball. The usual non-strict Dirichlet
P\'olya conjecture asserts that $\Pol_n=W_n$. In 1954 P\'olya asked
whether a planar region bounded by a closed curve satisfies the strict
inequality $|\Omega|\lambda_k(\Omega)>4\pi k$ at every rank~\cite{Polya}.
He later proved the non-strict bound for domains that tile the
plane~\cite{Tiles}.

\begin{theorem}\label{thm:compute}
Fix $n\geq1$. Given a rational $\delta>0$, one can compute rationals
$L,B$, a bounded polyhedral open set $P$ with rational vertices, and
a rank $j\geq1$ such that
\[
 L\leq\Pol_n\leq\frac{|P|\lambda_j(P)^{n/2}}{j}\leq B<L+\delta .
\]
\end{theorem}

For $n\geq2$, let
$a_k$ be the infimum of $\lambda_k(\Omega)^{n/2}$ at unit volume.
Colbois and El Soufi~\cite[Theorem~2.1 and Corollary~2.2]{CES} showed
by taking disjoint unions that $a_k$ is subadditive. Their argument
applies to arbitrary bounded open sets and gives
$\Pol_n=\inf_k a_k/k=\lim_{k\to\infty}a_k/k$.
Theorem~\ref{thm:compute} encloses this limit to prescribed accuracy.

The idea is to sample $k$ orthonormal low modes on a fine grid and keep
the vertices where the sampled vector is not small. The hat functions at
these vertices span a trial space with two properties. It occupies
little more volume than $\Omega$: where a kept hat sticks out of
$\Omega$, the modes drop from a large average to zero, and the gradient
pays for this. It nearly contains the modes, because the discarded
samples are small and can be shrunk to zero without raising the energy.
Deleting a sparse set of grid layers then cuts the kept vertices into
blocks of bounded size, and up to translation there are only finitely
many such blocks. Corollary~\ref{cor:alternative} deduces the
finite-time alternative announced in the introduction to~\cite{Disc}.

\section{Hat functions}

Weinberger~\cite[\S\S2--3]{Weinberger} sampled linear combinations of the
first $k$ eigenfunctions by cell averages and bounded their
finite-difference energy by their Dirichlet energy. We interpolate these
averages by hats. For scalar data the resulting operator is the
order-two tensor spline sampler of Costarelli and Vinti~\cite[Corollary~6.2]{CV}.
Bartels, Nochetto and Salgado~\cite[\S3]{BNS} used edge differences of
cell averages to control total variation. Here we need the Dirichlet
energy estimate after a contraction of the vector of averages.

Fix $h>0$. For $z\in h\mathbb Z^n$, let
$\phi_z(x)=\prod_{i=1}^n(1-|x_i-z_i|/h)_+$ be the multilinear hat. It is
positive exactly on the open cube $S_z=z+(-h,h)^n$. Let $a_z(f)$ be the average
of $f$ over the cell $Q_z=z+[0,h)^n$. For a finite set $J$ of vertices,
put
\[
 P_J=\bigcup_{z\in J}S_z,\qquad
 V_J=\operatorname{span}\{\phi_z:z\in J\}\subset H^1_0(P_J).
\]

\begin{lemma}\label{lem:interp}
Let $f\in H^1(\R^n;\R^b)$ have compact support, let $\Phi:\R^b\to\R^b$ be
$1$-Lipschitz with $\Phi(0)=0$, and put $v=\sum_z\Phi(a_z(f))\,\phi_z$.
Then
\[
 \|\nabla v\|_2\leq\|\nabla f\|_2,\qquad
 \|v-\Phi\circ f\|_2^2\leq\sum_z\int_{S_z}|f-a_z(f)|^2
 \leq4^{n+1}n\,h^2\|\nabla f\|_2^2 .
\]
\end{lemma}

\begin{proof}
On each grid cube, $\partial_iv$ is a convex combination of the
difference quotients $(\Phi(a_{z+he_i}(f))-\Phi(a_z(f)))/h$ along the
cube's edges parallel to $e_i$. The weights are products of
one-dimensional hats in the other coordinates. Each edge lies in
$2^{n-1}$ cubes, and its weight integrates to $h^n$ over them. Jensen's
inequality, the Lipschitz bound, and Jensen again for the averages give
\[
 \|\partial_iv\|_2^2\leq h^{n-2}\sum_z|a_{z+he_i}(f)-a_z(f)|^2
 \leq h^{-2}\|f(\cdot+he_i)-f\|_2^2\leq\|\partial_if\|_2^2 .
\]
The hats sum to one, so Jensen and the Lipschitz bound also give
$|v-\Phi\circ f|^2\leq\sum_z\phi_z|a_z(f)-f|^2$ pointwise. This is the
first inequality. For $x\in S_z$, $|f(x)-a_z(f)|^2$ is at most the
average of $|f(x)-f(y)|^2$ over $y\in Q_z$, and $x-y\in[-2h,2h]^n$. Since
the cells $Q_z$ tile $\R^n$,
\[
 \sum_z\int_{S_z}|f-a_z(f)|^2
 \leq h^{-n}\int_{[-2h,2h]^n}\|f(\cdot+t)-f\|_2^2\,dt
 \leq4^n\cdot4nh^2\|\nabla f\|_2^2 .
 \qedhere
\]
\end{proof}

\section{Transferring the low modes}

Fix a rational $s\in(0,\frac12)$, and put $q=1-2s$ and $h=4^{-n}s^3$.
Since $n\leq4^{n-1}$, the last bound in Lemma~\ref{lem:interp} is at most
$s^6\|\nabla f\|_2^2$. Let $\nu(J)$ count the eigenvalues at most
$q^{-2}$ of the Dirichlet energy on $V_J$ relative to the $L^2$ inner
product.

\begin{lemma}\label{lem:transfer}
Suppose $\lambda_k(\Omega)\leq1$. Let $\bu=(u_1,\ldots,u_k)$ list real
orthonormal eigenfunctions for $\lambda_1(\Omega),\ldots,\lambda_k(\Omega)$,
extended by zero, and let $H=\{z:|a_z(\bu)|>s^2\}$. Then
\begin{equation}\label{eq:transfer}
       |P_H|\leq|\Omega|+s^2k,\qquad \nu(H)\geq k-s^2|\Omega| .
\end{equation}
\end{lemma}

\begin{proof}
Here $\|\nabla\bu\|_2^2=\lambda_1+\cdots+\lambda_k\leq k$. Since $\bu=0$
on $S_z\setminus\Omega$, each $z\in H$ contributes at least
$s^4|S_z\setminus\Omega|$ to the sum in Lemma~\ref{lem:interp} with
$f=\bu$. Hence $s^4|P_H\setminus\Omega|\leq s^6k$, which is the volume
bound.

For the rank, let $Y\subset V_H$ be spanned by the eigenvectors with
eigenvalue at most $q^{-2}$, and let $\Pi$ be the orthogonal projection of
$L^2$ onto $Y^\perp$. Collect an orthonormal basis of
$\operatorname{span}\{u_1,\ldots,u_k\}\cap Y^\perp$ into
$f:\R^n\to\R^b$. Then $b\geq k-\nu(H)$ and
$\|\nabla f\|_2\leq\|f\|_2=\sqrt b$. Since $f=C\bu$ for a matrix $C$ with
orthonormal rows, $|a_z(f)|\leq|a_z(\bu)|\leq s^2$ for $z\notin H$.

Let $\Phi(0)=0$ and $\Phi(y)=(1-s^2/|y|)_+\,y$ for $y\ne0$. This map is
$1$-Lipschitz by the identity $|re-te'|^2=(r-t)^2+rt|e-e'|^2$ for unit
vectors $e,e'$, and it vanishes on the ball of radius $s^2$. The
components of $v=\sum_z\Phi(a_z(f))\phi_z$ therefore lie in $V_H$. As
$|\Phi(y)-y|\leq s^2$ and $f$ vanishes outside $\Omega$,
Lemma~\ref{lem:interp} gives
\[
 \|f-v\|_2\leq\|f-\Phi\circ f\|_2+\|\Phi\circ f-v\|_2
          \leq s^2\sqrt{|\Omega|}+s^3\sqrt b .
\]
The eigenvectors in $V_H$ are orthogonal for both mass and energy. Hence
$\Pi$ maps $V_H$ onto the span of those with eigenvalue above $q^{-2}$,
without raising the energy, and $\|\Pi v\|_2\leq q\|\nabla v\|_2\leq q\sqrt b$.
Since $\Pi$ fixes $f$,
\[
 \sqrt b=\|\Pi f\|_2\leq\|f-v\|_2+\|\Pi v\|_2
        \leq s^2\sqrt{|\Omega|}+(s^3+q)\sqrt b ,
\]
and $s^3+q\leq1-s$ gives $b\leq s^2|\Omega|$.
\end{proof}

\section{The finite calculation}

Choose an integer $K>W_n$. In~\eqref{eq:energy-one} we may then restrict
to $|\Omega|<Kk$. Take $(K+1)s<1$, so that Lemma~\ref{lem:transfer} loses
fewer than $sk$ modes and $|P_H|<(K+s^2)k$. Choose an integer $M$ with
$n\leq s^2Mh^n$.

\emph{Cutting.} We average over translates of a periodic grid, as in the
shifting argument of Hochbaum and Maass for geometric covering and
packing~\cite[\S2]{HM}. For each coordinate $i$, choose a residue $c_i$ modulo $M$
such that at most $\#H/M$ vertices $z\in H$ have $z_i/h\equiv c_i$. Delete
these vertices for $i=1,\ldots,n$. As the cells $Q_z\subset S_z$ are
disjoint, at most $n\#H/M\leq s^2h^n\#H\leq s^2|P_H|<sk$ vertices are
deleted. By min--max, each deletion lowers $\nu$ by at most one. The
deleted layers cut the remaining vertices into blocks $J$. Each block is
a translate of a subset of $\{0,h,\ldots,(M-1)h\}^n$, and vertices in
different blocks differ by at least $2h$ in some coordinate. Their cubes
$S_z$ are therefore disjoint, so volume, mass and energy all add over the
blocks, and
\begin{equation}\label{eq:blocks}
       \sum_J|P_J|\leq|\Omega|+s^2k,\qquad
       \sum_J\nu(J)\geq(1-2s)k=qk .
\end{equation}

\emph{Computing.} Over the $2^{M^n}$ subsets $J$ of
$\{0,h,\ldots,(M-1)h\}^n$, compute
\[
                   B=\min_{\nu(J)>0}\frac{|P_J|}{q^n\nu(J)} ,
\]
which has a candidate by~\eqref{eq:blocks}. This is rational arithmetic.
Each $P_J$ is a union of boxes with rational vertices, and the hats are
polynomial with rational coefficients on each grid cube, so the volumes
and the mass and stiffness matrices are rational. By Sylvester's law of
inertia, $\nu(J)$ is the number of nonpositive diagonal entries in a
rational congruence of the stiffness matrix minus $q^{-2}$ times the mass
matrix to diagonal form.

\emph{Bounds.} A minimizing $J$ gives $P=P_J$ and $j=\nu(J)$ with
$\lambda_j(P)\leq q^{-2}$ by min--max, hence
$|P|\lambda_j(P)^{n/2}/j\leq B$. Conversely, every block has
$|P_J|\geq q^nB\,\nu(J)$. Summing over~\eqref{eq:blocks} gives
$|\Omega|+s^2k\geq q^{n+1}Bk$ whenever $\lambda_k(\Omega)\leq1$ and
$|\Omega|<Kk$. Therefore
\[
 L:=q^{n+1}B-s^2\leq\Pol_n\leq\frac{|P|\lambda_j(P)^{n/2}}j\leq B .
\]
For any one such $\Omega$, \eqref{eq:blocks} also gives
$B<(K+s^2)/q^{n+1}$. So $B-L=(1-q^{n+1})B+s^2$ is bounded by an explicit
function of $s$ that tends to zero, and choosing $s$ before the
enumeration makes $B-L<\delta$. This proves Theorem~\ref{thm:compute}.

\section{A finite-time alternative}

Jiang and Lin~\cite[Theorem~1.3]{JL} gave an explicit energy above which
P\'olya's bound holds with a prescribed loss on a given bounded Lipschitz
domain in dimension $n\geq2$. Only finitely many eigenvalues of that
domain remain to be checked. In the following alternative the finite
test depends only on $n$ and $\epsilon$.

\begin{corollary}\label{cor:alternative}
Fix $n\geq1$. Given a rational $\epsilon\in(0,1)$, an algorithm returns in
finite time either a counterexample to the Dirichlet P\'olya conjecture
in dimension $n$ or a proof that
\[
                 \lambda_k(\Omega)>(1-\epsilon)\,4k^{2/n}
\]
for every bounded open $\Omega\subset\R^n$ of volume $\pi^n/\omega_n$ and
every $k\geq1$.
\end{corollary}

\begin{proof}
Since $W_n$ is computable, we can find rationals $w<W_n$ and $\delta>0$
with $w-\delta>(1-\epsilon)^{n/2}W_n$. Apply Theorem~\ref{thm:compute}
with this $\delta$. If $B<w$, then $|P|\lambda_j(P)^{n/2}/j<W_n$, and $P$
violates P\'olya's inequality. Otherwise
$\Pol_n\geq L>B-\delta\geq w-\delta>(1-\epsilon)^{n/2}W_n$. At volume
$\pi^n/\omega_n=2^{-n}W_n$, this says that
$\lambda_k(\Omega)^{n/2}>(1-\epsilon)^{n/2}2^nk$.
\end{proof}

\end{document}